\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{086562}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Cyclic gaps after erasures},pdfauthor={Jaden Wong},pdfsubject={Several large gaps under a shared deletion budget}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}

\newcommand{\E}{\mathbb E}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Extremal combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Cyclic gaps after erasures\par}
\vspace{.55em}
\noindent{\Large Several large gaps under a shared deletion budget\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05D99}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
How should $m$ marks be placed on a circle of $n$ integer sites to minimize the combined length of the two largest empty gaps after $k$ erasures? We prove that the same placement, obtained by rounding equally spaced positions down, is optimal for every $k$. The optimal score is the rounded-up mean weight of $k+2$ consecutive spacings, minus two, with a possible one-site correction. A two-sided test on remainders determines every correction in linear time. The proof uses the minimum and maximum of a centered prefix sum to fit either two heavy arcs or two light complementary arcs. For any number of gaps and arbitrary positive erasure costs we characterize feasible edge sets. For integral costs we give a dynamic program and a sharp bound on the improvement possible when the budget need hold only in expectation.
\end{abstract}

\section{One long silence or several?}

Put eight marks on twelve equally spaced sites. Erase two of them, leaving each erased site empty. How small can the sum of the two largest empty gaps be made in advance? With alternating spacings $1,2,1,2,1,2,1,2$ the two erasures can produce gaps of lengths $4$ and $1$. No placement can keep the sum below five. In contrast, if only one gap matters and three erasures are allowed, each block of four spacings has total distance six. The same placement is optimal in this case too, with five empty sites in the longest possible gap.

The two questions both involve four original spacings. For a single gap, these spacings are consecutive. With two gaps a second run is permitted, and this extra freedom forces a penalty even when the average over all consecutive windows is integral.

\lead{Conventions}
There are $m\ge1$ distinct marks on $n\ge m$ sites, in clockwise order. Use indices modulo $m$, with edge $i$ running from mark $i$ to mark $i+1$. Its length $w_i$ is a positive integer and $\sum_i w_i=n$. With one mark the unique edge is the whole circuit. A gap of distance $a$ contains $a-1$ empty sites. Erasure preserves the circumference.

Fix $1\le q\le m$. Erasing mark $i$ costs $c_i>0$, and the budget is $B\ge0$. At least $q$ marks must survive. Write $G_q(w,c,B)$ for the maximum sum of the $q$ largest gap lengths in empty sites. An equivalent rule allows the attacker to designate any $q$ of the resulting gaps, since taking the largest ones is then optimal. Unit costs with integer budget $k\le m-q$ are denoted by $G_q(w,k)$.

\lead{Related work}
The spacing vector of a rhythm records the distances between successive onsets. Demaine et al.~\cite{music} characterize evenly distributed rhythms through a sum of pairwise chordal distances. The construction used here belongs to the same family. Subtracting the integer part of the mean spacing gives a binary mechanical word, a classical source of balanced sequences \cite{mechanical}. Differences of floors also occur in Hajek's optimization of point process splittings \cite{hajek}. Our objective fixes the total number of selected edges and maximizes their weight over two disjoint arcs. Control of each single interval suffices for an upper bound. The need to fit both intervals at once is the issue in the converse.

Bengtsson and Chen \cite{segments} study maximum total score over disjoint segments of a linear sequence. In our cyclic version the total length is prescribed for unit costs. With unequal costs one can save the cost of erasing a mark by splitting a run at that mark. We compare the resulting problem with its Lagrangian relaxation, a standard approach to budgeted optimization also used for matching and matroid intersection \cite{budget}. The cutting argument in Section~\ref{cutsec} accounts separately for the empty site lost at each split.

\section{Which edges can be collected?}

For a set $S$ of edges put
\[
  W(S)=\sum_{i\in S}w_i,\qquad
  I(S)=\{i:i-1\in S,\ i\in S\}.
\]
Thus $I(S)$ lists the marks strictly internal to a selected run, with every mark included for the full circle. For a finite set $I$ let $C_d(I)$ be the sum of the $d$ cheapest costs on $I$, with $C_0(I)=0$ and $C_d(I)=+\infty$ when $d<0$ or $d>|I|$.

\begin{thm}[Cost of a selection]\label{selection}
The exact attack value is
\[
 G_q(w,c,B)=
 \max_{\substack{S\subseteq\{0,\ldots,m-1\}\\
 C_{|S|-q}(I(S))\le B}} W(S)-q .
\]
For each admissible selection an attack can erase precisely the $|S|-q$ cheapest internal marks. Ties can be resolved arbitrarily.
\end{thm}

\begin{proof}
Expand each of the $q$ designated surviving gaps into its original edges. These edge lists are disjoint, although neighboring gaps may have an endpoint in common. A list of $a$ edges crosses $a-1$ erased marks. The lists together use $|S|-q$ distinct erased marks from $I(S)$. Their cost cannot be smaller than the prescribed order statistic sum. The designated empty sites number $W(S)-q$.

Conversely, start with an admissible selection and keep every mark except the chosen $|S|-q$ internal marks. In a proper selection, each run has two boundary marks, both retained. Initially each selected edge is a separate piece. Erasing one of the chosen marks joins the adjacent pieces, reducing the count by one. This produces exactly $q$ gaps and accounts for every selected edge. In a full selection, $q$ marks remain. Starting the traversal at any of them partitions the entire circle into $q$ gaps, including the case $q=1$. The sum of the $q$ largest gaps can only be larger than or equal to the sum just constructed.
\end{proof}

A feature of the cost formula is that it uses one sorted list for the entire selection. For example, take
\[
 w=(6,1,5,2,7,3),\quad c=(4,2,5,1,4,3).
\]
Using indices from zero, select edges $2,3,4,5$. The eligible internal marks have costs $1,4,3$. For two designated gaps the minimum cost is $4$, obtained by erasing marks $3$ and $5$. The two distances are $7$ and $10$. The unselected edges contribute distances $6$ and $1$, so the score really is $15$.

\begin{center}
\begin{tabular}{c*{8}{r}}
\toprule
$ q\backslash B$&0&1&3&4&5&7&8&12\\
\midrule
1&6&6&9&9&13&15&16&22\\
2&11&12&14&15&18&19&21&22\\
3&15&17&18&20&20&21&21&21\\
\bottomrule
\end{tabular}
\end{center}
The table gives optimal scores for the same data. The jump in the first row at budget $12$ reflects the possibility of leaving only the endpoints of the unit edge. It is also possible for more money to have no effect. Three gaps can contain at most $24-3=21$ empty sites.

\section{The unit-cost reduction}

Call a nonempty proper edge set a union of $r$ runs when it has $r$ maximal connected strings of selected edges in cyclic order. Count the full circle as one run. Define
\[
 A_q(w,\ell)=\max\{W(S):|S|=\ell,\ S\text{ has at most }q\text{ runs}\}.
\]
\begin{cor}\label{unit}
For $0\le k\le m-q$, with $\ell=q+k$, we have
\[
                  G_q(w,k)=A_q(w,\ell)-q .
\]
An optimum uses all $k$ erasures.
\end{cor}
\begin{proof}
For a proper selection in $r$ runs, $|I(S)|=|S|-r$. Feasibility in Theorem~\ref{selection} is equivalent to
$q\le |S|\le\ell$ and $r\le q$. The full circle is feasible exactly when $\ell=m$. A nonempty proper selection can be enlarged by one adjacent edge without increasing the number of runs. Each such enlargement strictly increases weight. The reconstruction in the theorem then uses exactly $\ell-q$ erasures.
\end{proof}

It is important to allow \emph{at most} $q$ runs. With lengths $9,8,7,1,1,1$ and $(q,k)=(2,1)$, the best three edges form a single run. The intervening retained mark separates two designated gaps, even though no unselected edge separates them.

\lead{A complementary view}
If $1\le\ell<m$, a selection and its complement have the same number of runs. Consequently
\[
 A_q(w,\ell)=n-\min_{\substack{|T|=m-\ell\\
                         T\text{ has at most }q\text{ runs}}}W(T).
\]
When $q\ge\min(\ell,m-\ell)$ every set of size $\ell$ is feasible. In that range one simply takes the largest $\ell$ weights. For the design problem, write $n=am+t$, $0\le t<m$. The minimum over placements then equals
\begin{equation}\label{free}
             \min_w A_q(w,\ell)=a\ell+\min(t,\ell).
\end{equation}
Indeed, if two weights differ by at least two, transfer a unit from the larger to the smaller. Any selection gaining from this change contains the smaller and omits the larger. Switching their roles in the original selection gives at least as large a sum. Thus the maximum cannot increase. The sum of squared weights decreases, so the procedure ends with all weights in $\{a,a+1\}$. This proves \eqref{free}, including the full circle by direct inspection.

\section{An averaging bound with rigidity}

Write $\mu=n/m$ and $\alpha=\ell\mu$. The $m$ cyclic shifts of an $\ell$-edge window have mean weight $\alpha$. In particular $A_q\ge\ceil{\alpha}$. To understand when equality with the unrounded mean is possible, compare two windows with almost the same support.

\begin{thm}[Variation bound]\label{variation}
For $q\ge2$ and $1\le\ell<m$,
\[
 A_q(w,\ell)\ \ge\ \alpha+
      \frac{1}{2m}\sum_{i=0}^{m-1}|w_{i+1}-w_i|.
\]
More generally, for each $s$ with $1\le s\le m-\ell$ the same inequality holds with $w_{i+s}$ in place of $w_{i+1}$.
\end{thm}
\begin{proof}
Let $X_i$ be the weight of the $\ell$-edge window ending at $i$. Replacing its last edge by $i+s$ gives another selection of the same size, with at most two runs, since $i+s$ lies outside the window. Hence
\[
 A_q(w,\ell)\ge X_i+\max(0,w_{i+s}-w_i).
\]
Average over $i$. The signed differences sum to zero, so their positive parts sum to half the total absolute difference.
\end{proof}

This inequality supplies an inverse statement. A design within $\epsilon$ of the unrounded mean must have total adjacent variation at most $2m\epsilon$. Since a circuit from a smallest to a largest weight and back incurs variation at least twice the range, we also have
\[
             \max_i w_i-\min_i w_i\le m(A_q-\alpha).
\]
For integral $\alpha$, even a single unequal pair forces an extra unit in the maximum. This obstruction disappears for one gap.

\begin{prop}[One run]\label{one}
For $1\le\ell\le m$, the minimum of $A_1(w,\ell)$ is $\ceil{\alpha}$. If $\alpha$ is integral, the minimizers are exactly the placements whose spacing vectors are periodic under shift by $\gcd(m,\ell)$.
\end{prop}
\begin{proof}
Extend to all integer indices the sequence
\begin{equation}\label{mechanical}
    w_i^*=\floor{(i+1)\mu}-\floor{i\mu}.
\end{equation}
It is positive and $m$-periodic and sums to $n$ over a period. Any length $b$ window telescopes to a difference of floors, hence weighs either $\floor{b\mu}$ or $\ceil{b\mu}$. This attains the averaging bound. If $\alpha$ is integral and attained, all $\ell$-windows have equal weight. Subtraction of successive windows gives $w_i=w_{i+\ell}$. On the cyclic group this is equivalent to the claimed periodicity. The converse follows by the same subtraction and averaging.
\end{proof}

\lead{A first bound for several runs}

The balanced construction \eqref{mechanical} simultaneously controls many run lengths. Suppose $S$ is a proper selection in $r$ runs of lengths $b_1,\ldots,b_r$. Telescoping within each run gives
\[
 W^*(S)<\sum_{j=1}^r(b_j\mu+1)=\alpha+r .
\]
The strict inequality matters when the mean is integral. Including the lower bound and treating the full circle separately gives, for $\ell<m$,
\begin{equation}\label{band}
 \ceil{\alpha}\le \min_w A_q(w,\ell)
        \le \ceil{\alpha}+\min(q,\ell,m-\ell)-1.
\end{equation}

\section{An exact formula for two runs}\label{exact}

A second run introduces a packing question. Two individually heavy windows might overlap. We resolve that problem by giving the selected edges and the omitted edges equal roles. For $1\le\ell<m$ put $L=m-\ell$ and define
\begin{align}
 U_\ell&=\max_{0\le b\le\ell}
    \bigl(\ceil{b\mu}+\ceil{(\ell-b)\mu}\bigr),\label{upper}\\
 V_\ell&=n-\min_{0\le c\le L}
    \bigl(\floor{c\mu}+\floor{(L-c)\mu}\bigr).\label{lower}
\end{align}
The split lengths are integers. A zero part allows a single interval. Each expression is either $\ceil{\ell\mu}$ or $\ceil{\ell\mu}+1$.

\begin{thm}[Two intervals]\label{design}
For $1\le\ell<m$,
\[
   \min_w A_2(w,\ell)= A_2(w^*,\ell)=\min(U_\ell,V_\ell).
\]
Here $w^*$ is the spacing vector in \eqref{mechanical}, used for every $\ell$. For $2\le\ell<m$ the corresponding minimum of $G_2(w,\ell-2)$ is obtained by subtracting two. At $\ell=m$ the edge weight is always $n$.
\end{thm}

\begin{proof}
For the upper bound take $w^*$. Split a selection into at most two runs and bound each weight by the ceiling of its mean. This gives $U_\ell$. Split the omitted edges in the same way and bound each of their weights below by its floor. Subtracting from $n$ gives $V_\ell$.

For the converse take any spacing vector $w$ and form its centered prefix totals
\[
 P_0=0,\qquad P_j=\sum_{i=0}^{j-1}(w_i-\mu).
\]
They extend periodically since $P_m=0$. Cut the circle at a minimum of $P$, and relabel this point zero. Take a maximum at distance $D$ clockwise from the cut, with $0\le D\le m$. If the extrema agree we may take $D=0$.

Every arc starting at the minimum or ending at the maximum weighs at least its mean. Its excess equals the terminal prefix total minus the initial one. Arcs starting at the maximum or ending at the minimum weigh at most their means. All arc weights are integers.

\lead{Case $D\ge\ell$}
For any proposed split $b+d=\ell$, take the first $b$ and last $d$ edges of the stretch from the minimum to the maximum. These arcs are disjoint, possibly adjacent, and weigh at least $\ceil{b\mu}$ and $\ceil{d\mu}$. Maximizing over the split gives $A_2(w,\ell)\ge U_\ell$.

\lead{Case $D\le\ell$}
The return stretch from the maximum to the minimum has at least $L$ edges. For any split $c+e=L$, omit its first $c$ and last $e$ edges. These disjoint arcs weigh at most $\floor{c\mu}$ and $\floor{e\mu}$. Their complement has size $\ell$ and at most two runs. Minimizing the omitted weight bound gives $A_2(w,\ell)\ge V_\ell$.

At least one stretch is long enough for its assigned task. This proves the claimed lower bound, including ties and zero parts.
\end{proof}

The proof is constructive even if only an arbitrary competing placement is available. Scan its prefix totals once, then scan the splits of the appropriate length. This yields a witness of weight at least the minimax value in $O(m)$ operations. No search through pairs of starting positions is needed. The comparison also works for signed integer weights with fixed total $n$ if one asks only the interval question. Positivity is needed for the interpretation as spacings and for enlarging a selection in Corollary~\ref{unit}.

\section{Which lengths cost an extra site?}

The two split tests have a useful joint form. For $1\le j<m$ use the \emph{positive} remainder
\[
 \rho_j=1+((jn-1)\bmod m).
\]
In particular a multiple of $m$ has remainder $m$ in this convention. Put $\delta_\ell=1$ if there exist indices $i,j$ with
\[
  1\le i<\ell<j<m,\qquad
  \rho_i<\rho_\ell,\qquad \rho_j<\rho_\ell,
\]
and put $\delta_\ell=0$ otherwise.

\begin{cor}[Two-sided test]\label{test}
For $1\le\ell<m$ the optimal two-run weight is
\[
               \ceil{\ell n/m}+\delta_\ell .
\]
Thus all the optimal two-gap scores, for every allowed number of erasures, can be computed in $O(m)$ arithmetic operations.
\end{cor}

\begin{proof}
For any signed integer $a$ and positive integer $s$ write $r_s=1+((sa-1)\bmod m)$. Then
\[
         sa=m\bigl(\ceil{sa/m}-1\bigr)+r_s .
\]
For a proper split $s=u+v$ the sum $r_u+r_v$ is either $r_s$ or $r_s+m$. In the first case the two ceilings add to $\ceil{sa/m}+1$, and in the second they add to $\ceil{sa/m}$. The first case occurs exactly when $r_u<r_s$, since $1\le r_v\le m$. A split with a zero part never increases the ceiling.

Apply this calculation with $a=n$ and $s=\ell$. It gives the condition on $i$ for $U_\ell$ to exceed the rounded mean. For $V_\ell$, negate the two floors in \eqref{lower} and use $a=-n$ and $s=m-\ell$. The unsplit value becomes $n+\ceil{-(m-\ell)n/m}=\ceil{\ell n/m}$. Now $r_s=\rho_\ell$ and $r_u=\rho_{m-u}$, giving precisely the condition on $j$. Theorem~\ref{design} requires both conditions. One forward scan and one backward scan supply the minima strictly to the left and right for every position, with empty minima set to $+\infty$.
\end{proof}

\lead{A nonintegral example}
For $m=8$ and $n=11$ the spacings in \eqref{mechanical} are $(1,1,2,1,1,2,1,2)$. The table distinguishes the rounded mean from the attainable maximum on this optimal placement.
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
$\ell$ &1&2&3&4&5&6&7\\
\midrule
$\rho_\ell$ &3&6&1&4&7&2&5\\
$\ceil{\ell n/m}$ &2&3&5&6&7&9&10\\
$\delta_\ell$ &0&1&0&1&1&0&0\\
$\min_w A_2(w,\ell)$ &2&4&5&7&8&9&10\\
\bottomrule
\end{tabular}
\end{center}
At $\ell=4$ the split $1+3$ yields $2+5=7$, while omitting two pairs gives $11-2-2=7$. The two witnesses to the strict inequalities are $i=3$ and $j=6$. At $\ell=6$ there is a smaller remainder on the left alone. The six selected edges have weight at most nine on the displayed placement because the two omitted edges weigh at least two. For $k=0,\ldots,6$ the optimal empty-site scores are $2,3,5,6,7,8,9$, with the last value obtained from the full circle.

\lead{Integral mean}
Suppose $2\le\ell<m$ and $m\mid n\ell$. If $m\mid n$, every remainder is $m$, so the answer for two gaps is $\ell n/m-2$. Theorem~\ref{variation} makes constant spacing necessary for equality. Otherwise $\rho_1$ and $\rho_{m-1}$ are both strictly smaller than $\rho_\ell=m$. In this case $\ell=m-1$ is impossible since $m$ and $m-1$ are coprime. The answer for two gaps is therefore $\ell n/m-1$. This recovers the opening example, where a run of weights $2,1,2$ and a separate edge of weight $2$ give empty gaps of four and one.

For $m$ even and $n=(a+\tfrac12)m$ the remainders alternate between $m/2$ and $m$. Every even proper length costs one extra site and every odd length attains the rounded mean. The example illustrates why the strict inequalities in the test matter. Ties with an earlier or later minimum cannot force an increase.

\section{A budget algorithm on the original circle}

For nonnegative integral budgets and positive integral costs one can optimize without generating subsets or sorting internal costs. Cut the circle before edge zero. A bit $p$ records whether the previous edge was selected. At edge $i$ choose one row of the transition table.
\begin{center}
\begin{tabular}{lccrrr}
\toprule
Action & Required $p$ & New bit & Starts & Cost & Gain\\
\midrule
Skip & either & 0 &0&0&0\\
Start & either & 1 &1&0&$w_i$\\
Continue & 1 & 1 &0&$c_i$&$w_i$\\
\bottomrule
\end{tabular}
\end{center}
A start keeps mark $i$. A continuation erases it, so it requires two selected incident edges. Skipping keeps the mark even when the preceding edge was selected. This convention discards erasures outside the designated gaps, which Theorem~\ref{selection} permits.

For each possible initial bit $b$, initialize the table by
\[
 D_0(b,0,0)=0
\]
with other entries $-\infty$. The indices are current bit, starts and money spent. For a permitted row $(p,p',u,v,g)$, perform the update
\[
 D_{i+1}(p',s+u,t+v)\gets
 \max\{D_{i+1}(p',s+u,t+v),D_i(p,s,t)+g\}.
\]
Reset a new layer to $-\infty$ before updating it. Ignore entries exceeding $q$ starts or budget $B$. At the end keep only entries $D_m(b,q,t)$, maximize over $b,t$, and subtract $q$.

\begin{prop}
The algorithm returns $G_q(w,c,B)$ in $O(mq(B+1))$ operations and $O(q(B+1))$ working space for the value.
\end{prop}
\begin{proof}
Induction on the processed prefix proves that each entry stores the largest gain among traces with its indices. Matching the initial and final bits enforces the missing adjacency at the cut. In a closed trace every run starts with a start action, and every further start splits a run at a retained mark. In the full-circle case there is at least one start since $q\ge1$. Thus the starts partition all selected edges into exactly $q$ gaps. Conversely, use a start for each designated gap's first edge, continue on the rest and skip every other edge. Choose the initial bit according to the final edge. This encodes each reconstructed attack. There are a constant number of transitions per entry and only two consecutive layers need be live.
\end{proof}

For large numeric costs, use the total selected weight in place of expenditure. For each bit, start count and total weight keep only the least cost. Identical suffixes are available from the same bit. This gives $O(mq(n+1))$ operations and $O(q(n+1))$ working space. The dependence on a numeric parameter makes both bounds pseudo-polynomial for binary-encoded input.

\section{Counting attacks and pricing a budget}

The optimization recurrence has a counting version which distinguishes attacks from choices of designated gaps. For integral costs introduce indeterminates $x,y,z$. Let
\[
 P_i=\begin{pmatrix}
 1 & xz^{w_i}\\
 1 & (x+y^{c_i})z^{w_i}
 \end{pmatrix},\qquad
 P=\operatorname{tr}(P_0P_1\cdots P_{m-1}).
\]
The two rows are indexed by the previous bit, and the columns by the current bit. For $q>0$ the coefficient of $x^q y^b z^a$ counts closed traces with $q$ designated gaps, cost $b$ and total selected distance $a$. Indeed each matrix entry expands into one monomial per permitted action. The trace imposes the closure condition, and the choice of seam is fixed at edge zero even for a periodic vector. A given cyclic assignment of actions determines its own seam bit uniquely.

A trace counts only erasures inside the designated gaps. To count all erasure sets together with all choices of $q$ designated gaps, replace the upper left entry by $1+y^{c_i}$. Precisely when both incident edges are unselected, the mark may be erased outside the designated gaps. In all other cases an endpoint must be retained or an interior mark erased as specified by the original transitions. This gives a bijection for positive $q$. Write $\widetilde P$ for the resulting trace polynomial.

\begin{prop}[Unweighted marginal]\label{counting}
With unit costs and $0\le d\le m-q$,
\[
 [x^q y^d]\widetilde P(x,y,1)=
       \binom md\binom{m-d}q.
\]
If one samples a uniform $d$-set of erasures and then a uniform $q$-set of surviving gaps, the expected sum of their empty lengths is
\[
                       q\left(\frac{n}{m-d}-1\right).
\]
\end{prop}
\begin{proof}
Choose the erased marks first. Each surviving mark starts exactly one gap and there are $m-d$ of them. This proves the coefficient formula. Conditional on the erased set, the distances of the surviving gaps sum to $n$ and each is chosen with probability $q/(m-d)$. Linearity of expectation and subtraction of $q$ give the result.
\end{proof}

The expected score therefore ignores the placement, whereas the maximum can change substantially. Higher derivatives of the generating polynomial retain information lost by this first moment. For instance, multiplying the coefficient of $z^a$ by $a(a-1)$ and summing gives the second falling factorial moment after division by the count. One can perform the same calculation using only three polynomials in $x,y$ by carrying the value and the first two derivatives at $z=1$ through each multiplication.

\lead{Why a price can miss an optimum}
Another possible simplification is to charge $\lambda$ per unit of budget, optimize gain minus price, and search over $\lambda\ge0$. This computation uses only the bit and start count. It need not find a budget-optimal trace. A small example already occurs with three marks, one designated gap, unit costs and distances $(5,4,4)$. The best scores at budgets $0,1,2$ are $4,8,12$. To see strict failure, change the vector to $(5,1,5,1)$ on four marks. The first three scores become $4,5,10$. For a cost-one optimum to maximize the penalized objective it would have to satisfy both
\[
               5-\lambda\ge4,\qquad
               5-\lambda\ge10-2\lambda .
\]
They require $\lambda\le1$ and $\lambda\ge5$ simultaneously.

There is an exact interpretation of the resulting upper bound. Let $(t_j,v_j)$ range over the finitely many closed traces with $q$ starts, recording cost and score. Allow a distribution over traces subject to average cost at most $B$. Its best expected score is
\[
         \inf_{\lambda\ge0}\left\{\lambda B+
                         \max_j(v_j-\lambda t_j)\right\}.
\]
Indeed every term in braces bounds every such expectation. For the reverse inequality take the convex hull of the finitely many points. Its upper boundary, maximized over abscissae at most $B$, is a nondecreasing piecewise linear concave function of $B$, constant after its maximum. Each linear piece has a supporting line of nonnegative slope $\lambda$ touching a trace point. Evaluating this line gives equality, with endpoint budgets covered by a one-sided supporting slope. The cost-zero traces ensure feasibility at the left endpoint. A boundary point needs at most two traces in its mixture. In the four-mark example an equal mixture of cost zero and two has mean score seven at mean budget one, exceeding the hard-budget value by two.

\section{The cost of allowing an average budget}\label{cutsec}

Let $R_q(w,c,B)$ be the optimum under an average cost constraint, as in the preceding section. The following comparison applies even when a single mark costs more than the entire budget. For this section $B$ and all $c_i$ are integers, with $B\ge0$ and $c_i\ge1$. Write $R=R_q(w,c,B)$ and $G=G_q(w,c,B)$.

\begin{lem}[Cutting an expensive choice]\label{cut}
Consider a trace with $q$ designated gaps, cost $t$ and empty-site score $v$. One can cut its edge lists into $p+1$ groups, where
\[
           p(B+1)\le t,\qquad v\le(p+1)G+p .
\]
Each group uses at most $q$ pieces of the original lists and can be realized within budget $B$.
\end{lem}
\begin{proof}
Write the $q$ lists in any order, keeping the boundary between consecutive lists. Begin a group with the first edge, and keep a running cost initially zero. Crossing a list boundary adds no cost and starts a fresh piece in the same group. Within a list, add the next edge and the cost of the intervening erasure if the total still fits. Otherwise retain that mark, end the group and start the next group with the next edge at running cost zero.

Every group except the last accounts for at least $B+1$ of the original cost when charged its internal erasures and the single rejected erasure that ended it. These charges are disjoint, proving the cost inequality for $p$ cuts.

A group meets each original list in at most one piece. Erase precisely the internal marks of its pieces and keep all other marks. Each piece then gives one gap, since all its endpoints survive. These erasures form a subset of the original ones, so there are at least $q$ surviving marks. If needed, add other gaps to reach $q$ designations. Their scores are nonnegative, so the pieces in a group contribute at most $G$.

All selected edges are accounted for once. A cut replaces a gap of distance $a+b$ by gaps of distances $a,b$, losing exactly one empty site. Summing the group inequalities and restoring the $p$ lost sites gives the assertion.
\end{proof}

\begin{thm}[Sharp price bound]\label{price}
For integral costs and budget as above,
\[
        G+1\le R+1\le \left(2-\frac1{B+1}\right)(G+1).
\]
For each $B$ equality on the right is possible for one gap and arbitrarily large $G$. No finite multiplicative upper bound on $R$ in terms of $G$ alone holds when $G=0$ and $B>0$.
\end{thm}
\begin{proof}
The deterministic optimum is feasible for the average constraint. For the other direction Lemma~\ref{cut} gives
\[
 v+1\le \left(1+\frac{t}{B+1}\right)(G+1).
\]
Taking expectations and using $\E t\le B$ proves the bound.

For equality take two spacings $H+1,H+1$, both erasure costs $B+1$, and $q=1$. The hard budget leaves the marks intact, so $G=H$. Erasing one mark yields $2H+1$ empty sites. Choose that erasure with probability $B/(B+1)$ and otherwise do nothing. The expected cost is $B$ and the expected score is $H+B(H+1)/(B+1)$. This gives equality for every integer $H\ge0$, including the claimed obstruction at $H=0$.
\end{proof}

\lead{Unit costs}
For $c_i=1$ and $B=k\le m-q$, the part of the score coming from erased sites can be handled exactly. Assign each edge its original number of empty sites $z_i=w_i-1$ and put $F=G-k$. By Corollary~\ref{unit}, $F=A_q(z,q+k)$, using the same maximum for nonnegative weights. We claim
\begin{equation}\label{unitprice}
                   R-k\le \left(2-\frac1{k+1}\right)F .
\end{equation}

Indeed a trace of cost $t$ has score $t+\sum_{i\in S}z_i$. In the cutting procedure each group has at most $q$ pieces and at most $k$ internal erasures, hence at most $q+k$ edges in at most $q$ runs. Enlarge it to $q+k$ edges by adjoining neighbors. Nonnegativity shows that the original empty sites in each group number at most $F$. Cutting loses none of those sites. Thus $v\le t+(1+t/(k+1))F$, which gives \eqref{unitprice} by averaging.

For sharpness let $q=1$ and $m=2(k+1)$. Place $H$ original empty sites on each of two opposite edges and none elsewhere. Every window of $k+1$ edges contains exactly one such edge, so $F=H$. Mix the zero-cost score $H$ with a window of $k+2$ edges covering both special edges. The latter costs $k+1$ and yields $2H+k+1$. Giving it probability $k/(k+1)$ attains \eqref{unitprice}. For $k=1$ and $H=4$ this is exactly the four-mark example from the preceding section.

\section{Reproducible checks and a further question}

\lead{Direct optimization}
Run \texttt{python3 anc/check.py} with Python 3.10 or later. No external packages or data files are needed. The program rebuilds surviving gaps from every choice of erased marks, prices original edge subsets by Theorem~\ref{selection} and runs the closed trace recurrence. For each $1\le m\le5$ it compares the three answers for all $w\in\{1,3\}^m$, $c\in\{1,2\}^m$, $1\le q\le m$ and $0\le B\le\sum_i c_i$. The number of comparisons is
\[
             \sum_{m=1}^5 4^m m(1+3m/2)=51\,882.
\]
For each case it also interpolates all pairs of bounding budgets using rational arithmetic and checks Theorem~\ref{price}. This computes $R$ exactly since an optimum uses at most two traces. A hard optimum at a given endpoint may spend less than its allowance, which can only make the interpolation feasible at lower cost. Conversely the actual costs of any optimal pair are among the tested endpoints. The program checks \eqref{unitprice} in the 702 applicable cases and tests both equality constructions for $0\le k\le8$ and $H\in\{1,5,20\}$, taking $B=k$ for the weighted example.

\lead{Minimization over designs}
For $2\le m\le9$ and $m\le n\le m+6$ the program enumerates every positive composition of $n$ into $m$ parts, retaining rotations as separate vectors. For each placement and every $0\le k\le m-2$ it computes the two-gap score directly from erasures. It compares the minimum over placements with the two split bounds, the remainder test and the dynamic program on $w^*$. This covers $11\,432$ spacing vectors and $78\,651$ placement and budget pairs, giving $252$ minima. The full-circle case is included. These finite checks serve as independent tests of the formulas.

\lead{Formal scope}
The separate Lean 4.19.0 file proves the central comparison of Theorem~\ref{design} in prefix coordinates. In \texttt{TwoArcs.dominates}, a competing integral prefix function $W$ satisfies $W(i+m)=W(i)+n$ for every natural $i$, with $m>0$. Four nonnegative lengths $b,g,d,h$ sum to $m$. Starting at any index, the first and third pieces on the floor construction can be matched or exceeded by two pieces on $W$ with the same combined length. The formal proof locates both extrema of $mW(i)-ni$ and uses the complementary pair when necessary.

The lemma \texttt{SplitRounding.split} proves the ceiling identity for a single split with arbitrary integer numerators, using the positive remainder $m-((-x)\bmod m)$ for $x$. Other lemmas verify the identity between selected edges, starts and erasures, invariance of closed traces under moving the cut, and the optimality of the initial segment of sorted costs among equally long subsequences. The translation from gaps to traces, the evaluation of the split extrema and the complete two-sided test, the variation bound, the algorithms and the price bounds are justified in the text and lie outside the formal check.

\lead{Beyond two runs}
A single minimum and maximum give two endpoint intervals on each of the two stretches of the circle. For three runs these same extrema leave a third interval without a prescribed endpoint. Does the spacing vector \eqref{mechanical} still minimize $A_3(w,\ell)$ at every length? The first lengths beyond \eqref{free} have $4\le\ell\le m-4$. In this range one must control the relative positions of several favorable intervals to extend the present proof.

\end{document}